\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,textwidth=158mm,textheight=250mm,centering,headsep=12pt]{geometry}
\usepackage[hidelinks,unicode=true]{hyperref}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}{Problem}[section]
\theoremstyle{remark}

\DeclareMathOperator{\tc}{tc}
\DeclareMathOperator{\tp}{tp}
\DeclareMathOperator{\fc}{fc}
\DeclareMathOperator{\fp}{fp}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\F}{\mathbb F}
\hypersetup{pdftitle={Threshold covers and partitions of graphs},
  pdfauthor={Guoqing Wang and Jun Yue},
  pdfsubject={Extremal graph theory and edge partitions}}
\title[Threshold covers and partitions]{Threshold covers and partitions of graphs}
\author[G. Wang]{Guoqing Wang}
\address{School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China}
\email{gqwang1979@aliyun.com}
\author[J. Yue]{Jun Yue}
\address{School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China}
\email{yuejun06@126.com}
\date{}
\keywords{threshold graph, threshold dimension, edge partition, split graph, Ferrers graph, Hadamard matrix}
\subjclass[2020]{05C70, 05C35, 05C62, 05B20}
\begin{document}
\begin{abstract}
Erd\H{o}s, Ordman, and Zalcstein (\emph{SIAM J. Algebraic Discrete Methods}, 1987)
asked whether the ratio of the threshold partition number to the
threshold covering number can exceed $3/2$ and, if so, how large it can be.
In this paper, we show that the ratio is unbounded even when the
threshold covering number is two: the maximum threshold partition
number on $n$ vertices is $\Theta(\sqrt n)$ in this case, with the
same asymptotic order attained by split graphs.
More generally, the maximum ratio over $n$-vertex graphs with at least
one edge is bounded below by $n2^{-O(\sqrt{\log n})}$ and above by
$O(n\log\log n/\log n)$. The same bounds hold for the maximum ratio
of the Ferrers partition number to the Ferrers covering number of
$n$-vertex bipartite graphs.
\end{abstract}
\maketitle

\section{Introduction}

All graphs in this paper are finite and simple. For a graph $G$,
let $V(G)$ and $E(G)$ denote its vertex set and edge set, respectively.
For $v\in V(G)$, let $N_G(v)$ denote the set of neighbors of $v$ in $G$.
We call $G$ a \emph{threshold graph} if there is a weight function
$w\colon V(G)\to\mathbb R$ such that, for distinct vertices $u,v\in V(G)$,
$uv\in E(G)$ if and only if $w(u)+w(v)>0$.

A \emph{threshold cover} of $G$ is a family of threshold subgraphs
(not necessarily induced) whose edge sets cover $E(G)$. A threshold
cover with pairwise edge-disjoint members is a \emph{threshold partition}.
The \emph{threshold covering number} $\tc(G)$ and the \emph{threshold
partition number} $\tp(G)$ are the minimum sizes of a threshold cover
and a threshold partition of $G$, respectively. If $E(G)\ne\varnothing$,
then $1\le\tc(G)\le\tp(G)$; otherwise, $\tc(G)=\tp(G)=0$.
As adjoining isolated vertices preserves the threshold property,
the members of either family may be assumed to be spanning.

The threshold covering number, also known as the \emph{threshold
dimension}, was introduced by Chv\'atal and Hammer \cite{CH} in
connection with integer programming; see \cite{MP,FJ} for further
background and algorithmic results. In 1987, Erd\H{o}s, Ordman, and
Zalcstein \cite{EOZ} proved that $\tp(G)=\tc(G)$ for every triangle-free
graph $G$. They constructed a planar graph $G$ on ten vertices with
$\tc(G)=2$ and $\tp(G)=3$, as well as families of graphs $G$ for which
$\tp(G)-\tc(G)$ grows linearly in $|V(G)|$ while $\tp(G)/\tc(G)=3/2$.
These results led to the following problem.

\begin{problem}[\cite{EOZ}]\label{prob:EOZ}
Does there exist a graph $G$ with $E(G)\ne\varnothing$ such that
$\tp(G)/\tc(G)>3/2$? If so, how large can the ratio be?
\end{problem}

For any graph $G$ with $\tc(G)=1$, we have $\tp(G)=1$.
Thus the first nontrivial case of Problem~\ref{prob:EOZ} is
$\tc(G)=2$. For positive integers $n$ and $t$ for which there is
an $n$-vertex graph with threshold covering number $t$, let
\[
 M_t(n)=\max\{\tp(G):|V(G)|=n,\ \tc(G)=t\}.
\]
A graph is a \emph{split graph} if its vertex set admits a partition
into a clique and an independent set. The following theorem
determines the asymptotic order of $M_2(n)$, with the lower bound
attained up to a constant factor by split graphs.

\begin{theorem}\label{th:two}
For each $m\ge2$, there exists a split graph $S_m$ on $2m$ vertices
such that
\[
   \tc(S_m)=2,\qquad
   \tp(S_m)\ge \frac{\sqrt{8m+9}-3}{2}.
\]
Moreover,
\[
   M_2(n)=\Theta(\sqrt n)\qquad (n\to\infty).
\]
\end{theorem}

Theorem~\ref{th:two} answers the first part of Problem~\ref{prob:EOZ}
affirmatively. To address the second part, for $n\ge2$ let
\[
   R(n)=\max\left\{\frac{\tp(G)}{\tc(G)}:
      |V(G)|=n,\ E(G)\ne\varnothing\right\}.
\]
The next theorem bounds $\tp(G)$ in terms of $|V(G)|$ and $\tc(G)$
and gives asymptotic bounds on $R(n)$. Throughout, $\log$ denotes
the natural logarithm.

\begin{theorem}\label{th:ratio}
\begin{enumerate}
\item[(i)] Let $G$ be a graph of order $n$ and let $t=\tc(G)\ge1$. Then
\begin{equation}\label{eq:upper}
   \tp(G)\le 3t^{1+1/t}n^{1-1/t}.
\end{equation}
\item[(ii)] There exists an absolute constant $C$ such that, for all
sufficiently large $n$,
\begin{equation}\label{eq:main}
   n\,2^{-(2\sqrt2+o(1))\sqrt{\log_2 n}}
   \le R(n)\le C\frac{n\log\log n}{\log n}.
\end{equation}
The lower bound holds even when the maximum is restricted to split
graphs.
\end{enumerate}
\end{theorem}

Theorem~\ref{th:ratio}(i) implies $M_t(n)=O_t(n^{1-1/t})$ for fixed
$t$, with equality in order of growth for $t=2$ by
Theorem~\ref{th:two}. Moreover, $R(n)=n^{1-o(1)}$ and $R(n)=o(n)$
by Theorem~\ref{th:ratio}(ii), giving a quantitative answer to the
second part of Problem~\ref{prob:EOZ}.

The threshold parameters have natural analogues for bipartite graphs.
A \emph{Ferrers graph} (or \emph{chain graph}) is a bipartite graph in
which the neighborhoods of vertices in one partite set are linearly
ordered by inclusion. Let $B$ be a bipartite graph with a fixed
bipartition. The \emph{Ferrers covering number} $\fc(B)$ and the
\emph{Ferrers partition number} $\fp(B)$ are the minimum numbers of
spanning Ferrers subgraphs, respecting the given bipartition, whose
edge sets cover and partition $E(B)$, respectively; see
\cite{FJ,GLNP,London,Takaoka}. In Section~4, we obtain bounds on
$\fp(B)$ in terms of $\fc(B)$ and establish the same asymptotic bounds
as in Theorem~\ref{th:ratio}(ii) for the maximum ratio of these two
parameters.

The remainder of this paper is organized as follows. Section~2
proves Theorem~\ref{th:two} and the upper bounds in
Theorem~\ref{th:ratio}. Section~3 establishes the lower bound in
Theorem~\ref{th:ratio}(ii), and Section~4 derives the consequences
for Ferrers graphs.

\section{From threshold covers to partitions}

This section proves Theorem~\ref{th:two} and the upper bounds in
Theorem~\ref{th:ratio}. We first recall a characterization of
threshold graphs among split graphs.

\begin{lemma}[\cite{FJ,MP}]\label{lem:characterization}
Let $G$ be a split graph with vertex partition $(D,X)$, where $D$
is a clique and $X$ is an independent set. Then $G$ is a threshold
graph if and only if the family $\{N_G(x)\cap D:x\in X\}$ is
linearly ordered by inclusion.
\end{lemma}

Let $G$ be a threshold graph with weight representation $w$.
The vertices of positive weight form a clique, and the remaining
vertices form an independent set. For a linearly ordered set $D$,
a \emph{prefix} is an initial segment of that order, possibly empty
or equal to $D$. If $D\subseteq V(G)$ is ordered by nonincreasing
weight, then for each $x\in V(G)\setminus D$, the set $N_G(x)\cap D$
is a prefix. Conversely, any family of subsets of $D$ linearly
ordered by inclusion consists of prefixes of some common linear
order on $D$. Thus Lemma~\ref{lem:characterization} can
equivalently be formulated in terms of prefix neighborhoods.

The link between threshold and Ferrers covers is due to Golumbic;
see Yannakakis \cite{Yannakakis} and Francis and Jacob \cite{FJ}.

\begin{lemma}[\cite{FJ,Yannakakis}]\label{lem:golumbic}
Let $B=(D,X;E)$ be a bipartite graph with at least one edge, and
let $G$ be the split graph obtained from $B$ by completing $D$
to a clique. Then $\tc(G)=\fc(B)$.
\end{lemma}

Let $B=(D,X;E)$ and $G$ be as in Lemma~\ref{lem:golumbic}.
For each member $H$ of a threshold partition of $G$, deleting
the edges of $H$ within $D$ leaves a Ferrers subgraph of $B$,
since the sets $N_H(x)\cap D$, $x\in X$, are prefixes of the
nonincreasing weight order of $D$ in $H$. The resulting subgraphs partition $E(B)$ after
discarding any edgeless members. Hence
\begin{equation}\label{eq:link}
  \tc(G)=\fc(B),\qquad \fp(B)\le\tp(G).
\end{equation}

To construct split graphs with threshold covering number two, we
use the following result on crown graphs.

\begin{lemma}[\cite{London}]\label{lem:london}
Let $m\ge2$ be an integer and let $M$ be a perfect matching
of $K_{m,m}$. Then the crown graph $B_m=K_{m,m}-M$ satisfies
$\fp(B_m)=2$.
\end{lemma}

Although the crown graph admits a Ferrers partition with two
members, completing one of its partite sets to a clique can
produce a much larger threshold partition number.

\begin{proposition}\label{prop:crown}
Let $m\ge2$ be an integer and let $S_m$ be the split graph with
clique $D=\{d_1,\ldots,d_m\}$ and independent set
$X=\{x_1,\ldots,x_m\}$ such that, for $1\le i,j\le m$,
$d_ix_j\in E(S_m)$ if and only if $i\ne j$. Then $\tc(S_m)=2$ and
$m\le\binom{\tp(S_m)}2+2\tp(S_m)$.
\end{proposition}

\begin{proof}
The bipartite graph formed by the edges between $D$ and $X$ is
$B_m$. For each $i\in\{1,\ldots,m\}$, we have
$N_{B_m}(x_i)=D\setminus\{d_i\}$. Since $m\ge2$, these sets are
not linearly ordered by inclusion, and hence
$2\le\fc(B_m)\le\fp(B_m)=2$ by Lemma~\ref{lem:london}.
Lemma~\ref{lem:golumbic} then gives $\tc(S_m)=2$.

For the lower bound on $\tp(S_m)$, let $p=\tp(S_m)$ and let
$H_1,\ldots,H_p$ be a minimum threshold partition of $S_m$. For each
$j\in\{1,\ldots,p\}$, choose a clique $K_j$ of $H_j$ such that
$V(S_m)\setminus K_j$ is independent in $H_j$. Since $X$ is
independent in $S_m$ and the $H_j$ are pairwise edge-disjoint, we have
\begin{equation}\label{eq:intersect}
 |K_j\cap X|\le1,\qquad |K_j\cap K_\ell|\le1\quad(j\ne\ell).
\end{equation}

Let $I=\{i\in\{1,\ldots,m\}:x_i\notin\bigcup_{j=1}^pK_j\}$. By \eqref{eq:intersect},
$|I|\ge m-p$. If $|I|\le1$, then $m\le p+1\le2p$, as required.
Suppose that $|I|\ge2$. For each $i\in I$, choose
$h\in I\setminus\{i\}$. The edge $d_ix_h$ belongs to some $H_j$.
As $x_h$ belongs to none of the cliques $K_j$, we have $d_i\in K_j$.
Thus every $d_i$ with $i\in I$ belongs to at least one of these
cliques.

To bound $|I|$, first consider vertices of $D$ lying in at least
two of the cliques $K_j$. Choose an unordered pair of cliques
containing each such vertex. By \eqref{eq:intersect}, no pair can
be chosen for two distinct vertices. Hence there are at most
$\binom p2$ such vertices.

Next, consider $i\in I$ for which $d_i$ belongs to exactly one
of the cliques $K_j$. Suppose that there are distinct $i,h\in I$ and an index
$j\in\{1,\ldots,p\}$ such that $K_j$ is the unique clique
containing each of $d_i$ and $d_h$. As
$x_i$ and $x_h$ lie outside every $K_\ell$, the edges $d_ix_h$ and
$d_hx_i$ must both belong to $H_j$, whereas neither $d_ix_i$ nor
$d_hx_h$ belongs to $S_m$. Thus the neighborhoods of $x_i$ and
$x_h$ in $K_j$ are incomparable, contrary to
Lemma~\ref{lem:characterization}. There are therefore at most $p$
such indices in $I$. Combining the counts gives
$m-p\le |I|\le p+\binom p2$, as required.
\end{proof}

Proposition~\ref{prop:crown} gives
$\tp(S_m)\ge(\sqrt{8m+9}-3)/2$, as asserted in
Theorem~\ref{th:two}. In particular, $S_{10}$ has $\tc(S_{10})=2$
and $\tp(S_{10})\ge4$. For a matching upper bound in order of growth,
and more generally an upper bound for arbitrary covering number,
we use the following lemma.

\begin{lemma}\label{lem:split}
Let $G$ be a split graph with vertex partition $(D,X)$, where
$D$ is a nonempty clique and $X$ is an independent set, and let
$m=|D|$. Let $t\ge1$ be an integer. Suppose that there are $t$
linear orders on $D$ such that, for each $x\in X$, the set
$N_G(x)\cap D$ is the union of $t$ prefixes, one from each order. Then
\[
    \tp(G)\le3tm^{1-1/t}.
\]
\end{lemma}

\begin{proof}
We proceed by induction on $t$. If $t=1$, then $G$ is threshold
by Lemma~\ref{lem:characterization}, so $\tp(G)\le1$. Suppose
that $t\ge2$ and put $b=\floor{m^{1/t}}$. Partition $D$ into
$b$ consecutive nonempty blocks in the $t$th order, with sizes
differing by at most one. Arrange the blocks as rows of a
left-aligned array with $s=\ceil{m/b}$ columns, each containing
at most one vertex from each row. For each column, construct
a spanning subgraph whose clique consists of the vertices in
that column, ordered by increasing row index.

First, assign every edge of $G[D]$ joining two vertices in the
same column to the corresponding subgraph. For an edge joining
vertices in different rows and different columns, assign it to
the subgraph corresponding to the column of the endpoint in the
earlier row. This assigns each edge between distinct rows exactly
once. Within each column subgraph, the neighbors of a vertex
of $D$ outside the column are precisely the column vertices in
earlier rows and hence form a prefix of the column order. No
edge within a row has yet been assigned.

We next assign some edges between $D$ and $X$. For each $x\in X$,
fix prefixes $P_1(x),\ldots,P_t(x)$ of the respective orders with
$N_G(x)\cap D=\bigcup_{i=1}^tP_i(x)$. As the rows are consecutive
in the $t$th order, $P_t(x)$ consists of a sequence of initial
rows, possibly empty, and at most one partially covered row.
Assign all edges from $x$ to vertices in rows contained in
$P_t(x)$ to the subgraphs corresponding to their columns.
If there is a partially covered row, let $d$ be a vertex in
that row. Assign $xd$ to the subgraph corresponding to the
column of $d$ precisely when
$d\in P_t(x)\setminus\bigcup_{i=1}^{t-1}P_i(x)$.

For each $x\in X$, its neighbors in a column subgraph consist
of the column vertices in the initial rows associated with $P_t(x)$
and possibly the vertex in the partially covered row. The vertices outside the column
are independent, and their neighborhoods in the column,
including those of vertices in $D$, are prefixes of the same
order. Hence each column subgraph is threshold by
Lemma~\ref{lem:characterization}.

Let $D'$ be a row. The unassigned edges with an endpoint in
$D'$ form a split subgraph on $D'\cup X$ with clique $D'$. For $x\in X$,
if $D'\subseteq P_t(x)$, no edge between $x$ and $D'$ remains
unassigned. Otherwise, its unassigned neighbors in $D'$ are
precisely $\bigcup_{i=1}^{t-1}(P_i(x)\cap D')$. Each intersection
is a prefix of the corresponding restricted order. Thus in
either case the remaining neighborhood is a union of $t-1$
prefixes (all empty in the former case), and the induction
hypothesis applies to each row subgraph.

By construction, the row and column subgraphs partition $E(G)$.
Let $m_1,\ldots,m_b$ be the row sizes. By concavity and
$b\le m^{1/t}$,
\[
  \sum_{i=1}^b m_i^{1-1/(t-1)}
  \le b^{1/(t-1)}m^{1-1/(t-1)}
  \le m^{1-1/t}.
\]
For $t=2$, the first sum equals $b$, since all rows are nonempty.
Also, $b\ge m^{1/t}/2$, so
\[
 s=\ceil{m/b}\le 2m^{1-1/t}+1\le3m^{1-1/t}.
\]
Consequently, the column subgraphs and the threshold partitions
of the row subgraphs supplied by induction together give a
threshold partition of $G$ with at most
$s+3(t-1)m^{1-1/t}\le3tm^{1-1/t}$ members.
\end{proof}

We now apply Lemma~\ref{lem:split} to the split subgraphs
arising from a minimum threshold cover.

\begin{proof}[Proof of the upper bounds]
Let $G$ be an $n$-vertex graph with at least one edge, and let
$t=\tc(G)$. Fix a minimum threshold cover $T_1,\ldots,T_t$ of
$G$. For each $i\in\{1,\ldots,t\}$, choose a weight
representation $w_i$ of $T_i$ and let
$K_i=\{v\in V(G):w_i(v)>0\}$. Define
\[
 D_i=K_i\setminus\bigcup_{j<i}K_j\quad(1\le i\le t),\qquad
 D_{t+1}=V(G)\setminus\bigcup_{j=1}^tK_j .
\]
The nonempty sets among $D_1,\ldots,D_{t+1}$ partition $V(G)$. Each $D_i$ with
$i\le t$ is a clique in $G$, since $D_i\subseteq K_i$, and
$D_{t+1}$ is independent in $G$, since no edge of any $T_j$ has
both endpoints outside $K_j$.

Assign every edge between $D_i$ and $D_j$ (including $i=j$)
to index $\min\{i,j\}$. Since $D_{t+1}$ is independent, the
edges assigned to each index $i$ with $D_i\ne\varnothing$ and
$i\le t$ form a split subgraph $G_i$ on
$D_i\cup\bigcup_{r>i}D_r$, with clique $D_i$ and independent
set $\bigcup_{r>i}D_r$. For $x\in\bigcup_{r>i}D_r$,
\[
 N_{G_i}(x)=N_G(x)\cap D_i
 =\bigcup_{j=1}^t(N_{T_j}(x)\cap D_i).
\]
For each $j\in\{1,\ldots,t\}$, the set $N_{T_j}(x)\cap D_i$
is a prefix of the order of $D_i$ by nonincreasing $w_j$. Thus each $G_i$ satisfies
the hypotheses of Lemma~\ref{lem:split}.

Since the edge sets of the $G_i$ partition $E(G)$, applying
Lemma~\ref{lem:split} and concavity gives, for $t\ge2$,
\[
   \tp(G)\le3t\sum_{\substack{i\le t\\D_i\ne\varnothing}}
           |D_i|^{1-1/t}
   \le3t^{1+1/t}n^{1-1/t},
\]
The case $t=1$ is immediate, which proves \eqref{eq:upper}.

Taking $t=2$ in \eqref{eq:upper} gives $M_2(n)=O(\sqrt n)$.
For the matching lower bound, let $n\ge4$ and
$m=\floor{n/2}$. Take $S_m$ from Proposition~\ref{prop:crown}
and adjoin an isolated vertex if $n$ is odd. This does not
change either threshold parameter, since the threshold property
is preserved under taking induced subgraphs and adjoining
isolated vertices. Hence $M_2(n)=\Omega(\sqrt n)$, completing
the proof of Theorem~\ref{th:two}.

Finally, let $G$ be an $n$-vertex graph with at least one edge
and let $t=\tc(G)$. Combining \eqref{eq:upper} with the bound
$\tp(G)\le n-\sqrt n+1\le n$ of Erd\H{o}s, Ordman, and
Zalcstein \cite{EOZ} gives
\[
  \frac{\tp(G)}{\tc(G)}
       \le\min\{3t^{1/t}n^{1-1/t},\,n/t\}.
\]
For sufficiently large $n$, if $t\le\log n/\log\log n$, then
$n^{1/t}\ge\log n$ and $t^{1/t}\le2$, so the first bound
is at most $6n/\log n$. If $t>\log n/\log\log n$, then the
second bound is less than $n\log\log n/\log n$. Since
$\log\log n\ge1$ for all sufficiently large $n$, the upper bound
in \eqref{eq:main} follows with $C=6$.
\end{proof}

\section{A lower bound for the maximum ratio}

To prove the lower bound in Theorem~\ref{th:ratio}(ii), we use
a matrix formulation of Ferrers partitions. A zero-one matrix $Q$ is \emph{Ferrers} if there is a linear order
on its rows in which the ones in each column form a prefix.
The \emph{support} of $Q$ is the set of positions of its nonzero
entries. For a bipartite graph $B$ with a fixed bipartition,
a Ferrers partition of $B$ thus corresponds to a partition of
the support of its bipartite adjacency matrix into supports of
Ferrers matrices, whose row orders may differ.

Recall that a square matrix $W$ of order $m$ is a \emph{Hadamard
matrix} if its entries are in $\{-1,1\}$ and
$WW^{\mathsf T}=mI_m$, where $I_m$ is the identity matrix of order $m$. The following
inequality bounds sums over rectangular submatrices of $W$;
see \cite{KKN} for related discrepancy bounds.

\begin{lemma}[Lindsey's inequality, \cite{ES,KKN}]\label{lem:lindsey}
Let $W$ be an $m\times m$ Hadamard matrix, and let $U$ and $V$
be sets of row and column indices of $W$, respectively. Then
\begin{equation}\label{eq:lindsey}
 \left|\sum_{(u,v)\in U\times V} W_{uv}\right|
   \le\sqrt{m|U||V|}.
\end{equation}
\end{lemma}

We extend this rectangular estimate to Ferrers supports.

\begin{lemma}\label{lem:sum}
Let $W$ be an $m\times m$ Hadamard matrix and let $A$ be a set
of positions in $W$. Suppose that the supports of $p$ Ferrers
matrices of order $m$ partition $A$.
Let $L=1+\floor{\log_2m}$. Then
\begin{equation}\label{eq:signed}
 \left|\sum_{(u,v)\in A}W_{uv}\right|
       \le\sqrt{2mp|A|}\,L^{3/2}.
\end{equation}
\end{lemma}

\begin{proof}
First let $S$ be one of the Ferrers supports and let $a=|S|$.
Simultaneously permute the rows of $W$ and of $S$ so that the
positions in each column of $S$ form a prefix; the sum and the
Hadamard property are unchanged. Index the rows by $0,\ldots,m-1$.
For each integer $h$ with $0\le h<L$, define class $h$ to
consist of the columns of $S$ whose prefix length $\ell$
satisfies $2^h\le\ell<2^{h+1}$. Let $T_h$ be the number of
columns in class $h$. Then $\sum_{h=0}^{L-1}2^hT_h\le a$.

Fix a class $h$. For each column in this class, let $\ell$ be
its prefix length and decompose its prefix into consecutive
blocks of lengths given by the powers of two in the binary
expansion of $\ell$, in decreasing order. For each integer $j$
with $0\le j\le h$, each
column contains at most one block of length $2^j$, of the form
$[r2^j,(r+1)2^j)$ for some nonnegative integer $r$, since its
starting index is a sum of larger powers of two. As these blocks
lie in $[0,2^{h+1})\cap[0,m)$, at most $2^{h+1-j}$ distinct blocks
of length $2^j$ occur.

Each block, together with the columns of class $h$ whose
decompositions contain it, defines a rectangle. For fixed $h,j$,
there are at most $2^{h+1-j}$ such rectangles, with at most
$2^jT_h$ positions in total. As $h,j$ vary, these rectangles
partition the Ferrers support, since the blocks partition each
nonempty prefix.

By Lemma~\ref{lem:lindsey} and the Cauchy--Schwarz inequality,
for fixed $h,j$ the sum of the absolute values of the rectangle
sums is at most
\[
        \sqrt{m\,2^{h+1-j}\,2^jT_h}
        =\sqrt{2m\,2^hT_h}.
\]
Summing over $0\le j\le h<L$ and using Cauchy--Schwarz again
together with $\sum_{h=0}^{L-1}2^hT_h\le a$, the absolute value
of the sum over the Ferrers support is at most
\[
   \sqrt{2m}\sum_{h=0}^{L-1}(h+1)\sqrt{2^hT_h}
       \le\sqrt{2ma}
           \left(\sum_{h=0}^{L-1}(h+1)^2\right)^{1/2}
       \le\sqrt{2ma}\,L^{3/2}.
\]
Finally, let $a_1,\ldots,a_p$ be the sizes of the Ferrers
supports partitioning $A$, so $\sum_{i=1}^pa_i=|A|$. The bound
for a single support, the triangle inequality, and
Cauchy--Schwarz give
\[
 \left|\sum_{(u,v)\in A}W_{uv}\right|
 \le\sqrt{2m}\,L^{3/2}\sum_{i=1}^p\sqrt{a_i}
 \le\sqrt{2mp|A|}\,L^{3/2},
\]
as required.
\end{proof}

We use Lemma~\ref{lem:sum} to construct split graphs with a
large threshold partition number relative to their threshold
covering number.

\begin{proof}[Proof of the lower bound in Theorem~\ref{th:ratio}(ii)]
Let $k$ be a positive integer, and let $h_1,\ldots,h_k$ be
positive integers. Write $\F_2$ for the field with two elements.
For $1\le i\le k$, put $q_i=2^{h_i}$, and let
\[
 \Omega=\prod_{i=1}^k\F_2^{h_i},\qquad
 m=|\Omega|=\prod_{i=1}^kq_i.
\]
Let $G$ be the split graph with clique $D=\{d_u:u\in\Omega\}$
and independent set $X=\{x_v:v\in\Omega\}$. For $u=(u_1,\ldots,u_k)$
and $v=(v_1,\ldots,v_k)$ in $\Omega$, let $d_u$ and $x_v$ be
adjacent if and only if
\begin{equation}\label{eq:entry}
    u_i\cdot v_i=1
         \quad\text{for at least one }i\in\{1,\ldots,k\},
\end{equation}
where $\cdot$ denotes the standard dot product over $\F_2$.

To bound $\tc(G)$ from above, fix $i\in\{1,\ldots,k\}$ and
$z\in\F_2^{h_i}$. The pairs $(u,v)\in\Omega\times\Omega$ satisfying
$u_i=z$ and $z\cdot v_i=1$ form a rectangle. The corresponding edges between
$D$ and $X$, together with all edges of $G[D]$, form a threshold
subgraph by Lemma~\ref{lem:characterization}: the neighborhoods
in $D$ of vertices of $X$ are either the same fixed subset or
empty. By \eqref{eq:entry}, these subgraphs, taken over all $i$
and $z$, form a threshold cover of $G$. Hence
\begin{equation}\label{eq:tc}
 \tc(G)\le\sum_{i=1}^kq_i.
\end{equation}

To bound $\tp(G)$ from below, let $A\subseteq\Omega\times\Omega$
consist of the pairs satisfying \eqref{eq:entry}, and let $W$
be the matrix whose rows and columns are indexed by $\Omega$,
with entries
\[
 W_{uv}=(-1)^{\sum_{i=1}^k u_i\cdot v_i}.
\]
Identifying the indices with vectors in $\F_2^{h_1+\cdots+h_k}$
shows that $W$ is the standard Walsh--Hadamard matrix of order
$m$; see \cite{KKN}. Thus $WW^{\mathsf T}=mI_m$. The sum of all
entries is $m$, since the row indexed by the zero vector has
sum $m$ and every other row has sum zero.

To compute the sum over $A$, note that $W_{uv}=1$ outside $A$ and count those positions.
For each $i\in\{1,\ldots,k\}$ and each $u_i\in\F_2^{h_i}$,
the number of vectors $v_i\in\F_2^{h_i}$ satisfying
$u_i\cdot v_i=0$ is $q_i$ if $u_i=0$ and $q_i/2$ otherwise, since a nonzero linear functional
has a kernel of codimension one. Hence there are $(q_i^2+q_i)/2$
ordered pairs $(u_i,v_i)$ with zero dot product. Multiplying
over the $k$ coordinates and subtracting from the total sum of
$W$ yields
\[
    \sum_{(u,v)\in A}W_{uv}
        =m-\prod_{i=1}^k\frac{q_i^2+q_i}{2}.
\]
If $m\ge2^{k+1}$, then
\[
 \prod_{i=1}^k\frac{q_i^2+q_i}{2}-m
 \ge2^{-k}m^2-m\ge2^{-k-1}m^2.
\]

Let $B$ be the spanning bipartite subgraph of $G$ consisting
of the edges between $D$ and $X$. A minimum Ferrers partition
of $B$ partitions $A$ into $\fp(B)$ Ferrers supports. Set
$L=1+\floor{\log_2m}$. Applying Lemma~\ref{lem:sum} with
$|A|\le m^2$, using the preceding lower bound on the sum over
$A$ in absolute value and $\tp(G)\ge\fp(B)$ from \eqref{eq:link},
we obtain
\begin{equation}\label{eq:tp}
  2^{-k-1}m^2\le\sqrt{2m^3\fp(B)}\,L^{3/2},\qquad
  \tp(G)\ge\fp(B)\ge\frac{m}{8\cdot4^kL^3}.
\end{equation}

For sufficiently large $n$, let $d=\floor{\log_2(n/2)}$ and
$k=\floor{\sqrt{d/2}}$. Choose positive integers $h_1,\ldots,h_k$
summing to $d$ and differing by at most one, which is possible
since $d\ge k$. Then $n/4<m=2^d\le n/2$ and $d\ge k+1$, so
$m\ge2^{k+1}$ as required for \eqref{eq:tp}. Adjoining $n-2m$
isolated vertices to $G$ yields an $n$-vertex split graph with
the same threshold parameters.

It remains to estimate the ratio for these parameters. Since
$L=d+1$ and $\sum_{i=1}^kq_i\le k2^{\ceil{d/k}}$,
\eqref{eq:tc} and \eqref{eq:tp} give
\[
 R(n)\ge\frac{m}{8k(d+1)^3\,2^{2k+\ceil{d/k}}}.
\]
Writing $s=\sqrt{d/2}$, we have $k=s+O(1)$ and
$2k+d/k-4s=2(k-s)^2/k$, so
$2k+\ceil{d/k}=2\sqrt{2d}+O(1)$. Moreover,
$\log_2(8k(d+1)^3)=O(\log d)=o(\sqrt d)$ and
$d=\log_2n+O(1)$. These estimates give the lower bound in
\eqref{eq:main}, including the assertion for split graphs.
\end{proof}

\section{Consequences for Ferrers graphs}

Using \eqref{eq:link}, we transfer the bounds for threshold
partitions to Ferrers partitions. We first consider a fixed
Ferrers covering number.

\begin{corollary}\label{cor:fixed}
Let $B=(D,X;E)$ be a bipartite graph with $E\ne\varnothing$,
and let $t=\fc(B)$. Then
\[
 \fp(B)\le3t\min\{|D|,|X|\}^{1-1/t}.
\]
\end{corollary}

\begin{proof}
Let $G$ be obtained from $B$ by completing $D$ to a clique.
A Ferrers cover of $B$ with $t$ members gives $t$ linear orders
on $D$ such that, for each $x\in X$, the set $N_G(x)\cap D$
is the union of $t$ prefixes, one from each order. By
Lemma~\ref{lem:split} and \eqref{eq:link},
$\fp(B)\le\tp(G)\le3t|D|^{1-1/t}$. The Ferrers property is
symmetric in the two partite sets, since a bipartite graph is
Ferrers if and only if it has no induced $2K_2$ \cite{London}.
Interchanging $D$ and $X$ gives $\fp(B)\le3t|X|^{1-1/t}$,
completing the proof.
\end{proof}

For the corresponding extremal ratio in bipartite graphs,
let $n\ge2$ and define
\[
 F(n)=\max\left\{\frac{\fp(B)}{\fc(B)}:
 |V(B)|=n,\ B\text{ bipartite},\ E(B)\ne\varnothing\right\}.
\]

\begin{corollary}\label{cor:ratio}
There exists an absolute constant $C$ such that, for all
sufficiently large $n$,
\[
 n\,2^{-(2\sqrt2+o(1))\sqrt{\log_2 n}}
 \le F(n)\le C\frac{n\log\log n}{\log n}.
\]
In particular, $F(n)=n^{1-o(1)}$ and $F(n)=o(n)$.
\end{corollary}

\begin{proof}
Let $B$ be any $n$-vertex bipartite graph with at least one
edge, and let $G$ be the split graph obtained from $B$ by
completing one partite set to a clique. Then $|V(G)|=n$ and
$\fp(B)/\fc(B)\le\tp(G)/\tc(G)$ by \eqref{eq:link}. Thus $F(n)\le R(n)$, and the upper bound follows
from Theorem~\ref{th:ratio}(ii).

For the lower bound, take the bipartite graph $B$ in the proof
of Theorem~\ref{th:ratio}(ii). The rectangles indexed by $i$ and
$z$ give a Ferrers cover with at most $\sum_{i=1}^kq_i$ members,
while \eqref{eq:tp} bounds $\fp(B)$ from below. Adjoining isolated
vertices preserves both Ferrers parameters, since the Ferrers
property is preserved under taking induced subgraphs and
adjoining isolated vertices. Choosing the parameters as in
Section~3 and adjoining $n-2m$ isolated vertices therefore
gives the required lower bound on $F(n)$.
\end{proof}

Thus the ratio in the question of Erd\H{o}s, Ordman, and
Zalcstein is unbounded even for split graphs with threshold
covering number two, for which the maximum threshold partition
number is $\Theta(\sqrt n)$. Without restricting the covering
number, both extremal ratios $R(n)$ and $F(n)$ are
$n^{1-o(1)}$ but sublinear.

\section*{Declaration of generative AI and AI-assisted technologies}
During the preparation of this manuscript, the authors used a large language model to assist with mathematical exploration, verification of arguments, organization, and language editing. The authors take responsibility for all mathematical statements, proofs, references, and the final text.


\begin{thebibliography}{99}
\bibitem{CH}
V. Chv\'atal and P. L. Hammer,
\href{https://doi.org/10.1016/S0167-5060(08)70731-3}{Aggregation of inequalities
in integer programming}, Ann. Discrete Math., 1 (1977), pp.~145--162.
\bibitem{EOZ}
P. Erd\H{o}s, E. T. Ordman, and Y. Zalcstein,
\href{https://doi.org/10.1137/0608012}{Bounds on threshold dimension
and disjoint threshold coverings},
SIAM J. Algebraic Discrete Methods, 8 (1987), pp.~151--154.

\bibitem{ES}
P. Erd\H{o}s and J. Spencer, \emph{Probabilistic Methods in
Combinatorics}, Akad\'emiai Kiad\'o, Budapest, 1974.

\bibitem{FJ}
M. C. Francis and D. Jacob,
\href{https://doi.org/10.1016/j.disc.2023.113364}{The lexicographic method
for the threshold cover problem}, Discrete Math., 346 (2023), 113364.

\bibitem{GLNP}
L. Gy\H{o}rffy, A. London, G. V. Nagy, and A. Pluh\'ar,
\href{https://doi.org/10.46298/dmtcs.15361}{Partitions of $K_n$ into special
bipartite graphs}, Discrete Math. Theor. Comput. Sci., 27 (2025), no.~3,
Paper 24.

\bibitem{KKN}
M. Karchmer, E. Kushilevitz, and N. Nisan,
\href{https://doi.org/10.1137/S0895480192238482}{Fractional covers and
communication complexity}, SIAM J. Discrete Math., 8 (1995), pp.~76--92.

\bibitem{London}
A. London, \href{https://doi.org/10.61091/ars166-02}{Edge partitions
into induced-$2K_2$-free bipartite graphs},
Ars Combin., 166 (2026), pp.~15--26.

\bibitem{MP}
N. V. R. Mahadev and U. N. Peled,
\emph{Threshold Graphs and Related Topics},
Annals of Discrete Mathematics, vol.~56, North-Holland, Amsterdam, 1995,
\href{https://doi.org/10.1016/S0167-5060(06)80008-7}{Chapter~6}.
\bibitem{Takaoka}
A. Takaoka,
\href{https://doi.org/10.1016/j.dam.2019.10.028}{Recognizing simple-triangle
graphs by restricted 2-chain subgraph cover}, Discrete Appl. Math.,
279 (2020), pp.~154--167.
\bibitem{Yannakakis}
M. Yannakakis,
\href{https://doi.org/10.1137/0603036}{The complexity of the partial
order dimension problem}, SIAM J. Algebraic Discrete Methods,
3 (1982), pp.~351--358.
\end{thebibliography}
\end{document}